\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,geometry,xcolor,fancyhdr,microtype}
\usepackage[hypertexnames=false]{hyperref}
\definecolor{ink}{HTML}{142F42}
\definecolor{accent}{HTML}{14645C}
\definecolor{soft}{HTML}{4A606C}
\hypersetup{colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent,
pdftitle={No exact Hausdorff gauge for the exceptional parameters of contracted rotations},
pdfauthor={Qizheng Duan}}
\fancypagestyle{first}{\fancyhf{}
\fancyfoot[L]{\footnotesize\sffamily\color{soft}Research preprint \quad 1 January 2027}
\fancyfoot[R]{\small\bfseries\sffamily\color{ink}\thepage}}
\newtheoremstyle{pfplain}{8pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{0.5em}{}
\theoremstyle{pfplain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\ee}{\mathrm{e}}
\newcommand{\rd}{\mathrm d}

\newcommand{\subhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}

\title{No exact Hausdorff gauge for the exceptional parameters of contracted rotations}
\author{Qizheng Duan}
\date{1 January 2027}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\color{ink}\bfseries Qizheng Duan}\hfill
{\sffamily\footnotesize\href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
\vspace{1pt}\noindent{\sffamily\footnotesize
\href{mailto:damienduan888@gmail.com}{damienduan888@gmail.com}\enspace $\cdot$\enspace
Alternate \href{mailto:13991239918@163.com}{13991239918@163.com}}\par
\vspace{8pt}
\newcommand{\hh}{\mathcal H}
\newcommand{\FF}{\mathcal F}
\newcommand{\XX}{\mathcal X}
\newcommand{\D}{\operatorname{diam}}
\newcommand{\length}{\operatorname{Leb}}
\newcommand{\content}{\mathcal C}
\newcommand{\bbar}{\mathcal B}
\newcommand{\smalltitle}[1]{\subhead{#1}}
\noindent{\sffamily\bfseries\small\color{accent}METRIC NUMBER THEORY\quad / \quad HAUSDORFF MEASURES}
\par\vspace{6pt}\noindent{\color{ink}\rule{\linewidth}{1pt}}\par\vspace{5pt}
\noindent{\color{ink}\sffamily\bfseries\fontsize{21}{25}\selectfont
No exact Hausdorff gauge for the exceptional\\parameters of contracted rotations\par}
\vspace{7pt}
\noindent{\sffamily\color{soft}Research preprint \enspace$\cdot$\enspace Unrefereed}
\par\vspace{9pt}
\begingroup\small\noindent\textbf{Abstract.}
For the image of all irrational slopes under a fixed exponential
Sturmian coding, we give a series test for every Hausdorff gauge.
The measure is zero or non-$\sigma$-finite. This gives a proposed
negative answer to a question of Kwon. For packing measure we obtain an exact multiple of outer Lebesgue measure in slope space at the critical logarithmic gauge. We estimate the cost of
covers at every sufficiently small scale, without a doubling
assumption. The main estimate bounds a sum of reciprocals of the
largest cell masses of a probability under successive Farey
partitions. We prove it by summing the losses of a concave
functional along chains with a fixed rational endpoint. The proof
is elementary and uses no computer enumeration. A Lean 4 proof of the dichotomy for the ceiling series accompanies the paper.
\par\endgroup

\section{The question and the series test}\label{sec:question}
Put $\XX=(0,1)\setminus\mathbb Q$. For $\beta>1$ let
\begin{equation}\label{eq:kwon}
 f_\beta(x)=\sum_{j\ge0}
     \frac{\lceil(j+1)x\rceil-\lceil jx\rceil}{\beta^{j+1}},
 \qquad x\in\XX,\qquad \widetilde E_\beta=f_\beta(\XX).
\end{equation}
Kwon \cite[p.~295]{Kwon} asked for a function $h$ with
$0<\hh^h(\widetilde E_\beta)<\infty$. Such a function is called an
exact dimension function or an exact Hausdorff gauge. Here and below
$\beta$ is fixed and $h$ may depend on it. For $0<a<1$, the
parameters $b\in[0,1)$ for which $x\mapsto\{ax+b\}$ has irrational
rotation number form the set $E_a=(a^{-1}-1)\widetilde E_{1/a}$,
with braces denoting fractional part
\cite{LN,JO,JO2}. The statements concern the entire parameter set for
a fixed contraction.

A gauge $h$ is nondecreasing, finite, positive away from zero,
with $h(0)=h(0+)=0$. We put
\[
 \hh_\delta^h(E)=\inf\Big\{\sum_i h(\D U_i):
                 E\subseteq\bigcup_i U_i,\ \D U_i\le\delta\Big\},
 \qquad \hh^h(E)=\lim_{\delta\downarrow0}\hh_\delta^h(E),
\]
using countable covers. A gauge need not be continuous or doubling.
Write
\[
                 \bbar_m(h)=\sum_{k\ge m}
                         \frac1{4^k h(\exp(-2^k))}.
\]
In reciprocal estimates we use $1/\infty=0$.

\begin{theorem}\label{thm:kwon}
For every $\beta>1$, every gauge $h$, and $m=\lfloor\log_2\log(1/\delta)\rfloor$,
\begin{equation}\label{eq:main}
             \hh_\delta^h(\widetilde E_\beta)
                 \asymp_\beta \bbar_m(h)^{-1}
                \quad\text{for all sufficiently small }\delta .
\end{equation}
Both the constants and the scale threshold can be chosen
independently of $h$. In particular,
\[
 \boxed{\displaystyle
 \hh^h(\widetilde E_\beta)=
 \begin{cases}
   0 &\text{if }\bbar_0(h)=\infty,\\
   \infty &\text{if }\bbar_0(h)<\infty.
 \end{cases}}
\]
In the second case, every subset whose inverse image has positive
outer Lebesgue measure has non-$\sigma$-finite $\hh^h$ measure.
The same conclusions hold for $E_a$, with constants depending on $a$.
\end{theorem}

\subhead{Earlier results}
For $h_s(t)=(\log(1/t))^{-s}$ at small $t$, Kwon
\cite{Kwon} obtained zero measure for $s>2$. Janson and
\"Oberg \cite[Theorem 6.1 and Problem 6.5]{JO} bounded the measure
at $s=1,2$. Their recent preprint \cite[Theorems 3.7 and 3.10]{JO2}
gives infinity for $0<s<2$ and zero for $s\ge2$, and compares
measures for doubling gauges in a transformed metric.
Bonahon and Zhu \cite[Proposition 36 and Lemma 39]{BZ}
had already established dimension two and zero two-dimensional
measure in the Farey metric. Theorem~\ref{thm:kwon} concerns the
full range of gauges. Restricted sets of slopes can have a positive
finite measure, as in \cite[Corollary 3.9]{JO2}.

\subhead{Examples}
Put $L=\log(1/t)$ and take $h(t)$ comparable at small $t$ to
\[
             L^{-2}(\log L)^\alpha(\log\log L)^\theta .
\]
Then the measure is zero if $\alpha<1$ or if
$\alpha=1$ and $\theta\le1$. In all other cases it is
non-$\sigma$-finite. This follows by testing
$\sum_{k\ge2} k^{-\alpha}(\log k)^{-\theta}$. With $\alpha>1$
the content in \eqref{eq:main} is of order
$m^{\alpha-1}(\log m)^\theta$ as $\delta\downarrow0$.
For $\alpha=\theta=1$ the measure is still zero.

\subhead{Strategy}
A level of the Farey partition has order $N^2$ gaps, but gaps
near a rational of small denominator can be much longer than
$N^{-2}$. Uniform-cost covers at one level miss the cumulative
effect of these exceptional gaps. The next two sections give a
simultaneous estimate over all levels. Sections~\ref{sec:cover}
and~\ref{sec:jumps} turn it into the series test.

\section{A bound for probabilities on Farey gaps}\label{sec:prob}

Let $\FF_N$ consist of the open gaps in $[0,1]$ cut by the
reduced fractions of denominator at most $N$, including $0/1,1/1$.
When using gaps to cover $\XX$ we silently intersect them with
$\XX$. For adjacent endpoints $p/u<q/v$ we have
\begin{equation}\label{eq:farey}
            qu-pv=1,\quad u,v\le N<u+v,\quad |I|=1/(uv).
\end{equation}
Indeed start with $0/1,1/1$. Between any pair with determinant
of absolute value one, each primitive interior vector is
a positive coprime integer combination of the endpoint vectors,
by the integer inverse matrix. The first possible denominator is
$u+v$, attained only by the mediant $(p+q)/(u+v)$. Inserting it
preserves the determinant property. This proves
\eqref{eq:farey} by induction and exhibits the binary tree of gaps.
The split of a node $I$ occurs at order $s(I)=u+v$.

\begin{theorem}[Largest cell mass]\label{thm:prob}
Every probability measure $\mu$ on $\XX$ satisfies
\begin{equation}\label{eq:mass}
        \sum_{k\ge0}
        \frac1{4^k\displaystyle\max_{I\in\FF_{2^k}}\mu(I)}
                  \le 67\,584 .
\end{equation}
The constant is chosen for convenience.
\end{theorem}
The measure may be singular or atomic on $\XX$. An atom at an
irrational belongs to precisely one cell at each level. The
proof only uses additivity on the cells.

For any node $I$ let $d_I=\mu(I)/|I|$. Put
\[
   S(N)=\sum_{I\in\FF_N}|I|\sqrt{d_I},\qquad
   E(I)=|I|\sqrt{d_I}
             -\sum_{I'\ \mathrm{child\ of}\ I}|I'|\sqrt{d_{I'}} .
\]
By concavity $E(I)\ge0$. Telescoping gives
\begin{equation}\label{eq:tel}
     S(M)-S(N)=\sum_{M<s(I)\le N}E(I),
     \qquad \sum_I E(I)\le S(1)=1 .
\end{equation}
A local form is useful. If $d_I>0$ and finitely many splits
partition $I$ into leaves $I'$, then
\begin{equation}\label{eq:local}
  \sum_{\text{nodes split}}E
       =\frac1{2\sqrt{d_I}}\sum_{\text{leaves }I'}
          |I'|\big(\sqrt{d_{I'}}-\sqrt{d_I}\big)^2 .
\end{equation}
Expanding the square gives the identity. In particular one can
retain just one leaf to bound the total loss from below.

\begin{lemma}[Balanced gaps]\label{lem:endpoints}
Let $J\in\FF_M$ and $L\ge8M$. The gaps of $\FF_L$ in $J$
whose two denominators exceed $L/8$ have total length at least
$|J|/2$.
\end{lemma}
\begin{proof}
Put $t=\lfloor L/8\rfloor\ge M$. Inside a gap of $\FF_t$
with denominators $a,b$, only the two extreme $\FF_L$ gaps
can have an endpoint of denominator at most $t$. By
\eqref{eq:farey} their total length is at most
\[
          \frac{1/a+1/b}{L-t}
          \le \frac{2t}{L-t}\frac1{ab}\le\frac2{7ab}.
\]
Sum over the gaps of $\FF_t$ in $J$.
\end{proof}

\section{Proof of the largest cell mass bound}\label{sec:proof}

Fix $N=2^k$ and set
\[
       W=W_k=N^2\max_{I\in\FF_N}\mu(I),\qquad
       M=M_k=\lfloor N/(256W)\rfloor .
\]
Each gap in $\FF_N$ has length at least $N^{-2}$, so $d_I\le W$
there and on every coarser partition. In particular $W\ge1$.
If $M=0$, use $1/W\le256/N$. The sum for these $k$ is at most
$512$. For the rest, take the parents $J\in\FF_M$ with
$d=d_J\ge1/2$. They carry at least half the mass.

\subhead{A scale for each parent}
Within $J$ use the intermediate order
\begin{equation}\label{eq:L}
  L=L_J=\left\lfloor\frac{N\sqrt d}{16W}\right\rfloor ,
       \qquad 8M\le L\le N/16,\qquad L\ge\frac{N\sqrt d}{32W}.
\end{equation}
Indeed $1/2\le d\le W$ and $N\ge256W$. Consider the balanced
gaps $I$ from Lemma~\ref{lem:endpoints}. Write $u$ for the larger
denominator of $I$, breaking ties in favour of the left, and
$v$ for the other. These choices depend only on $I$.

\subhead{A chain for each persistent density}
If $d_I\ge d/2$, keep the endpoint of denominator $u$ fixed
and follow the chain of splits from $I$ to its descendant
$I_*\in\FF_N$ at that endpoint. Then
\[
  |I_*|\ge\frac1{uN},\qquad
  d_{I_*}\le\frac{Wu}{N}\le\frac{\sqrt d}{16}\le\frac{d_I}4 .
\]
The last step uses $d\ge1/2$. Apply \eqref{eq:local} to the
partition of $I$ into $I_*$ and all the siblings left behind.
The summand from $I_*$ alone gives
\begin{equation}\label{eq:charge}
    \sum_{\text{splits on the chain}}E
            \ \ge\ \frac{\sqrt{d_I}}{8uN}=:t(k,I).
\end{equation}
In this case $v>L/8\ge N\sqrt d/(256W)$ and
$\sqrt{d_I}\ge\sqrt d/2$, so
\[
                  |I|d/W\le4096\,t(k,I).
\]
For a balanced gap with $d_I<d/2$ put $t(k,I)=0$ and use
$\sqrt d-\sqrt{d_I}\ge\sqrt d/4$. Since $d\le W$, this gives
\[
    |I|d/W
    \le \frac{16}{\sqrt d\sqrt W}|I|(\sqrt{d_I}-\sqrt d)^2.
\]
Thus every balanced gap is covered by one of two estimates.

\subhead{Adding the parents}
Their balanced gaps occupy at least half the length of each $J$.
Sum the two bounds within $J$ and apply \eqref{eq:local} down
to order $L$. Writing $E_J$ for the total loss in $J$ down to
order $N$ gives
\[
       \frac{\mu(J)}W
       \le \frac{64}{\sqrt W}E_J
          +8192\sum_{\text{balanced }I\subseteq J}t(k,I).
\]
Let $T_k$ sum all these $t(k,I)$ over the chosen parents.
The parents are disjoint and their total mass is at least $1/2$.
Hence
\begin{equation}\label{eq:total}
       \frac1W\le
          \frac{128}{\sqrt W}\big(S(M)-S(N)\big)+16384\,T_k .
\end{equation}

\subhead{Two summations}
For the first term, a split of order $s$ contributes only if
$M<s\le N$. Then $N/(256W)<s$, whence
\[
  \sum_{k:\ M_k<s\le2^k}\frac1{\sqrt{W_k}}
      \le\sum_{2^k\ge s}\min\{1,\sqrt{256s/2^k}\}
      \le 9+\frac1{\sqrt2-1}<12 .
\]
By \eqref{eq:tel} the first terms sum to at most $128\cdot12$.

For the second, fix a starting node $I$. It occurs at most once
at each $k$. Only $N=2^k$ varies on the right of
\eqref{eq:charge}, so the sum of its positive contributions
is at most twice its first one. Pay the latter with the losses
on the corresponding chain. A split node can lie on at most
two such chains, one for each endpoint. Indeed, going down one
step while retaining a fixed endpoint makes its denominator
strictly smaller than the other. It cannot be the chosen endpoint
of any later starting node on that path. This is why the larger
denominator was used. Therefore
\[
                    \sum_k T_k\le 2\cdot 2\sum_I E(I)\le4 .
\]
Together the estimates give
$512+128\cdot12+16384\cdot4=67\,584$.
This proves Theorem~\ref{thm:prob}.\hfill$\square$

\section{The cost of a cover}\label{sec:cover}

For a sequence of positive costs $c_k$, and a finite starting index $0\le m\le n\le\infty$,
let $V_{m,n}(Y)$ denote the infimum cost of covering $Y\subseteq\XX$
by gaps in $\FF_{2^k}$, $m\le k\le n$, at cost $c_k$ per gap.
A repeated gap may be used at any level where it occurs. Put
\[
                  B_{m,n}=\sum_{k=m}^n\frac1{4^k c_k}.
\]
Write $|Y|^*$ for outer Lebesgue measure.

\begin{theorem}[Arbitrary level costs]\label{thm:cover}
For every sequence of positive costs and every $Y\subseteq\XX$,
\begin{equation}\label{eq:cost}
       \frac{(|Y|^*)^2}{64B_{m,n}}
           \le V_{m,n}(Y)\le V_{m,n}(\XX)
           \le\frac{67\,584}{B_{m,n}} .
\end{equation}
\end{theorem}
\begin{proof}
First suppose $n<\infty$. Make a forest from the successive
partitions, with a node at each level even if the cell stays
unchanged. Give a bottom node capacity $c_n$. Going up, set each
capacity equal to the smaller of its own cost and the sum of
its children's capacities. The sum $V$ of the root capacities
is $V_{m,n}(\XX)$, by induction on the remaining levels.
Send the full capacity of each root down the tree, splitting the
mass at every step among the children without exceeding their
capacities. This is possible by construction. On the final cells
spread mass uniformly by length and divide by $V$. This gives a
probability on $\XX$ with every level-$k$ cell of mass at most
$c_k/V$. Theorem~\ref{thm:prob} implies $VB_{m,n}\le67\,584$.
For $n=\infty$ take arbitrarily long finite initial ranges.

For the lower bound let $\ell_N(x)$ be the length of the gap
in $\FF_N$ containing $x$. For every $D>0$,
\begin{equation}\label{eq:tail}
       \big|\{x\in\XX:\ell_N(x)>D/N^2\}\big|
                         \le 16/D .
\end{equation}
Indeed by \eqref{eq:farey} one denominator exceeds $N/2$ and
the smaller denominator $u$ is less than $2N/D$. At most $u+1$
endpoints with denominator $u$ have at most two incident gaps each,
of length at most $2/(uN)$ when $u$ is the smaller denominator.
Summing $4(u+1)/(uN)$ proves \eqref{eq:tail}.

We may assume $\theta=|Y|^*>0$ and $B=B_{m,n}<\infty$.
Remove all points with $\ell_{2^k}(x)>32Bc_k/\theta$
for at least one $k$ in the given range. By \eqref{eq:tail}
the total length removed is at most
$\sum_k16\theta/(32B4^k c_k)=\theta/2$.
Each covering gap that meets the remaining set has length at most
$32B/\theta$ times its cost. The remaining outer measure is at
least $\theta/2$. This proves the first inequality for finite and
infinite ranges alike.
\end{proof}

\subhead{The Farey metric}
For distinct $x,y\in\XX$ let $Q(x,y)$ be the least denominator
of a rational strictly between them and put $d_F(x,y)=1/Q(x,y)$.
This is the Farey ultrametric of \cite{BZ,JO2}.
For a gauge $u$ and $m\ge0$, put
\[
                        U_m=\sum_{k\ge m}\frac1{4^k u(2^{-k})}.
\]
With the same non-strict scale convention as before, the content
in this metric satisfies
\begin{equation}\label{eq:farey-content}
      \frac{(|Y|^*)^2}{256U_m}
         \le \hh^u_{2^{-m},F}(Y)
         \le \frac{67\,584}{U_m}
\end{equation}
for every $m\ge0$. Indeed the gaps of $\FF_{2^k}$ have diameter
at most $1/(2^k+1)$. Apply \eqref{eq:cost} with costs $u(2^{-k})$
for the upper bound. Conversely, a set of diameter $t$ with
$2^{-k-1}\le t<2^{-k}$ lies in one gap of $\FF_{2^k}$.
If $t=2^{-m}$, it meets at most two gaps of $\FF_{2^m}$.
For $m>0$ it lies in a single gap at order $2^m-1$, and the
next order inserts at most one mediant in that gap. For $m=0$
there is just one gap. Hence use
\[
 c_m=\min\{u(2^{-m-1}),u(2^{-m})/2\},\qquad
 c_k=u(2^{-k-1})\quad(k>m).
\]
The replacement gaps have total cost at most $u(t)$ in each
case. Singletons do not affect outer Lebesgue measure. Now
$B_{m,\infty}\le4U_{m+1}+2/(4^m u(2^{-m}))\le4U_m$,
proving the lower bound by \eqref{eq:cost}.

\section{Exponential jumps on rational parameters}\label{sec:jumps}
Let $U$ be a bounded, nonempty open interval. Assign a summable
nonnegative weight $w(p/d)$ to each reduced rational in $U$,
with $d>0$. Write, for irrational $x\in U$,
\[
                       F(x)=\sum_{p/d\in U,\ p/d<x}w(p/d).
\]
Adjoining the two one-sided values at every rational, or the
two inner endpoint limits of $U$, does not change any Hausdorff
content under consideration, since these are countably many
additional points.

\begin{theorem}[Separate hypotheses for the two bounds]\label{thm:general}
Put $m=\lfloor\log_2\log(1/\delta)\rfloor$.
For sufficiently small $\delta$, the following statements hold
uniformly over gauges $h$.
\begin{enumerate}
\item If $w(p/d)\le C\exp(-cd)$, then
\[
           \hh_\delta^h(F(U\setminus\mathbb Q))
                    \le C_1/\bbar_m(h).
\]
\item Suppose $w(p/d)\ge\exp(-Cd)$ for all fractions in $U$
with $P\mid p$, or for all with $P\mid d$, for some fixed
integer $P\ge1$. Let $J$ be a closed interval inside $U$
not meeting an integer, and $Y\subseteq J\setminus\mathbb Q$.
Then
\[
          \hh_\delta^h(F(Y))\ge
                  c_1 (|Y|^*)^2/\bbar_m(h).
\]
\end{enumerate}
The constants and scale thresholds may depend on the stated data
and intervals. All exponential rates are positive.
\end{theorem}

\begin{proof}
For the upper bound, cover $U$ by finitely many unit intervals
with integer endpoints. In each, extend the weights outside $U$
by zero. Integer translation preserves reduced denominators.
The image inside any gap of $\FF_N$ has diameter at most
\[
           C\sum_{d>N}(d+1)\exp(-cd)\le C'\exp(-c'N).
\]
Choose a fixed nonnegative integer $s$ such that
$C'\exp(-c'2^{j+s})\le\exp(-2^j)$ for all sufficiently large $j$.
Use $\FF_{2^{j+s}}$ at cost $h(\exp(-2^j))$ for $j\ge m+1$.
All the image diameters are at most $\delta$.
By Theorem~\ref{thm:cover} the cost per unit interval is at most
$67\,584\,4^s/\bbar_{m+1}(h)$. Since $h$ is nondecreasing,
\begin{equation}\label{eq:tail-shift}
     \bbar_{m+1}(h)
         =\frac14\sum_{j\ge m}\frac1{4^j h(\exp(-2^{j+1}))}
         \ge\frac14\bbar_m(h).
\end{equation}
This proves the upper estimate, including the case of a divergent
series.

For the lower estimate we first locate two fractions of the
required type near a gap. Take $a/u<x<b/v$ in the original unit
interval, with $bu-av=1$ and the endpoints consecutive at order
$N$. Work in the original coordinates to keep track of divisibility.
For $P\mid p$ choose $1\le z\le P$, $z\equiv a\pmod P$, then
choose $k'\equiv b\pmod P$ with
\[
                       N\le k'u-zv<(P+1)N .
\]
The step size $Pu$ is at most $PN$. The fraction
\[
             x_-=\frac{k'a-zb}{k'u-zv}
                 =\frac au-\frac{z}{u(k'u-zv)}
\]
has residues $(0,1)$ modulo $P$. Its numerator is still a
multiple of $P$ after reduction. Interchanging the endpoints
gives $x_+>b/v$, with residues $(0,-1)$. For $P\mid d$
use $z\equiv u$ and $k'\equiv v$ instead, giving residues
$(-1,0)$ and $(1,0)$. In both cases the reduced denominators
are at most $(P+1)N$, and
\begin{equation}\label{eq:barrier}
       x_+-x_-\le \frac1{uv}+\frac{P}{uN}+\frac{P}{vN}
                          \le (1+2P)\ell_N(x).
\end{equation}
Since $\ell_N(x)\le1/N$, both points are in $U$ when $x\in J$
and $N$ is sufficiently large, uniformly on $J$.

Choose an integer $s\ge0$ with $2^s>C(P+1)$. For
$0<t\le\delta$ let $j$ be the unique integer with
\[
             \exp(-2^{j+1})<t\le\exp(-2^j),\qquad N=2^{j-s}.
\]
Then $j\ge m$. Each of the two jumps in \eqref{eq:barrier} has
size at least $\exp(-C(P+1)N)>t$. Hence the irrational preimage
of any interval of length $t$ containing $F(x)$ lies in
$[x_-,x_+]$. This argument only uses the specified subfamily of
jumps.

Assume $\theta=|Y|^*>0$ and $\bbar_m(h)<\infty$, and put
\[
       c_j=h(\exp(-2^{j+1})),\qquad
       B=\sum_{j\ge m}\frac1{4^{j-s}c_j}
            =4^{s+1}\bbar_{m+1}(h)\le4^{s+1}\bbar_m(h).
\]
By \eqref{eq:tail} remove from $Y$ a set of outer measure at
most $\theta/2$ so that every remaining $x$ satisfies
$\ell_{2^{j-s}}(x)\le32Bc_j/\theta$ simultaneously for all
$j\ge m$. Given a cover of $F(Y)$ at scale $\delta$, replace
the sets by their closed interval hulls. Retain those meeting
the image of the remaining set. Each such interval of positive
length $t$ has preimage of outer measure at most
\[
                  (1+2P)32Bc_j/\theta
                         \ \le\ (1+2P)32B h(t)/\theta .
\]
The specified family of jumps is dense by \eqref{eq:barrier},
so singleton preimages have zero length. Summing forces the
covering cost to be at least $\theta^2/(64(1+2P)B)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kwon}]
Summation by parts and the expansion of a ceiling at irrational
$x$ give
\begin{align*}
     f_\beta(x)
      &=(1-\beta^{-1})\sum_{j\ge1}\lceil jx\rceil\beta^{-j},
     &\lceil jx\rceil&=1+\sum_{1\le i<j}\mathbf1_{\{i/j<x\}} .
\end{align*}
Collecting the nonnegative terms for each reduced fraction gives
\begin{equation}\label{eq:weights}
        f_\beta(x)=\frac1\beta+
              \sum_{\substack{0<p/d<x\\(p,d)=1}}
                        \frac{1-\beta^{-1}}{\beta^d-1}.
\end{equation}
The weight lies between $(1-\beta^{-1})\beta^{-d}$ and
$\beta^{-d}$. Both hypotheses of Theorem~\ref{thm:general} hold
with $P=1$. Take, for example, $J=[1/4,3/4]$ in the lower bound.
Multiplying the weights by a fixed positive scalar preserves
both exponential bounds after changing constants, so the same
proof works for $E_a$.

When $\bbar_0(h)=\infty$ all its tails are infinite, and the
content vanishes. When it converges, the tails decrease to zero.
Every set whose irrational preimage has positive outer measure
then has infinite measure, by first restricting to some $J$ as
above. In particular every set of finite measure has a preimage
of outer measure zero. A countable union of such preimages cannot
have positive outer measure. This proves non-$\sigma$-finiteness.
\end{proof}

\subhead{The rotation parameter}
For completeness we verify the known correspondence used in
the introduction. For $0<a<1$ the increasing degree-one lift is
\[
           G_b(y)=ay+b+(1-a)\lfloor y\rfloor .
\]
For $0\le b<1$ the integers $z_n=\lfloor G_b^n(0)\rfloor$
are between $0$ and $n$. They are superadditive by monotonicity
and $G_b(y+1)=G_b(y)+1$. Thus $z_n/n$ has a limit, and
integer bounds on any initial point show the same rotation number
is obtained from every orbit.

For irrational $\rho\in(0,1)$ set
\begin{align*}
 b(\rho)&=(1-a)^2\sum_{n\ge1}a^{n-1}\lceil n\rho\rceil
             =(a^{-1}-1)f_{1/a}(\rho),\\
 H(t)&=\frac{b(\rho)}{1-a}
        +(1-a)\sum_{n\ge1}a^{n-1}\lfloor t-n\rho\rfloor .
\end{align*}
Here $0<b(\rho)<1$, since $1\le\lceil n\rho\rceil\le n$
and the upper inequality is sometimes strict. We have
$H(0)=0$, $H(t+1)=H(t)+1$, and $H$ is strictly increasing
by density of the fractional parts of $n\rho$. Consequently
$\lfloor H(t)\rfloor=\lfloor t\rfloor$. Shifting the series gives
$G_{b(\rho)}(H(t))=H(t+\rho)$, so the rotation number is $\rho$.
The series for $b(\rho)$ is continuous at each irrational
parameter by uniform convergence. If $b>b(\rho)$, take a slightly
larger irrational $\rho'$ with $b(\rho')<b$. Monotonicity of
the lifts gives rotation number at least $\rho'>\rho$.
The reverse argument treats $b<b(\rho)$. This proves uniqueness
and the stated set identity.

\section{An exact packing measure}\label{sec:packing}

The same slope set admits a positive finite packing measure.
We give the normalization explicitly. Write $P^h_\delta(E)$ for
the supremum of $\sum_i h(t_i)$ over disjoint closed intervals
centred in $E$ with positive diameters $t_i\le\delta$. Put
\[
 P^h_0(E)=\lim_{\delta\downarrow0}P^h_\delta(E),\qquad
 \mathcal P^h(E)=\inf_{E\subseteq\bigcup_i E_i}\sum_i P^h_0(E_i),
 \qquad A_h=\limsup_{t\downarrow0} h(t)\log^2(1/t).
\]
The infimum uses countable covers. Passing to this outer measure
matters even for a countable dense subset. No numerical factor
is included in our definition.

\begin{theorem}\label{thm:packing}
For every $\beta>1$, gauge $h$ with $A_h<\infty$, and
$Y\subseteq\XX$,
\begin{equation}\label{eq:packing}
        \boxed{\displaystyle
        \mathcal P^h(f_\beta(Y))=
             \frac{A_h}{(\log\beta)^2}|Y|^*.}
\end{equation}
If $A_h=\infty$ and $|Y|^*>0$ then the image has
non-$\sigma$-finite packing measure.
For $E_a$ use $\beta=1/a$ with the same formula.
In particular $h(t)=\log^{-2}(1/t)$ near zero gives
Hausdorff measure zero and packing measure $(\log\beta)^{-2}$
on $\widetilde E_\beta$.
\end{theorem}

\begin{lemma}\label{lem:dense}
Fix $0<\eta<1/2$ and any sequence of orders $N_j\to\infty$.
For almost all $x\in\XX$, infinitely often both denominators
of its $\FF_{N_j}$ gap exceed $(1-\eta)N_j$.
The exceptional set may depend on the sequence.
\end{lemma}
\begin{proof}
The local distribution of denominator pairs is known much
more precisely \cite[Theorem 1.3]{AC}. We give the short
counting argument needed here. Fix $J\in\FF_M$ with denominators
$a,b$. At order $N\ge12M/\eta$ put $L=\lfloor\eta N/2\rfloor$.
Construct interior fractions $p/d$ using positive coprime
coefficients for the two endpoint vectors, bounded respectively by
$X=\lfloor L/(2a)\rfloor$ and $Z=\lfloor L/(2b)\rfloor$.
This gives $d\le L$. At least $XZ/4\ge L^2/(36ab)$ pairs
are coprime, since the fraction lost to a common divisor
is at most $\sum_{k\ge2} k^{-2}<3/4$.

If $q/v$ is the right neighbour of $p/d$ at order $N$,
then $N-d<v\le N$ and
\[
       \frac pd<\frac qv<\frac{q-p}{v-d}.
\]
The last two fractions have determinant of absolute value one
and both denominators exceed $(1-\eta)N$. They form a gap at
order $N$. Indeed $q/v$ is strictly inside $J$ since its
denominator exceeds $M$, and no fraction of denominator at most
$N$ can intervene, including the right endpoint of $J$.
The difference of the two vectors recovers $p/d$, so these
gaps are distinct. Each has length at least $1/N^2$.
Together they occupy at least $\eta^2|J|/324$ of $J$.

Starting beyond any given index, take successive orders from
the sequence, each at least $12/\eta$ times the last.
At each step at least this fixed proportion of every remaining
gap is removed. Thus the set avoiding the indicated gaps forever
has length zero. Take the countable union over starting indices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:packing}]
Return to the jump function of Section~\ref{sec:jumps} with
positive weights and assume, uniformly as $d\to\infty$,
\[
       c-o(1)\le -\frac{\log w(p/d)}d\le C+o(1),
                    \qquad 0<c\le C<\infty .
\]
We show for $A_h<\infty$ and any $Y\subseteq U\setminus\mathbb Q$
that
\begin{equation}\label{eq:pack-two}
 \frac{A_h}{C^2}|Y|^*\le\mathcal P^h(F(Y))
                        \le\frac{A_h}{c^2}|Y|^* .
\end{equation}
Use the translated Farey partitions in all unit intervals.

For the upper bound take a closed interval $J$ inside $U$
and $0<c''<c'<c$. A packing interval of diameter $t$ centred
at $F(x)$ for irrational $x\in J$ contains the image of every
irrational in the gap of $x$ of order
$N=\lceil\log(1/t)/c''\rceil$ when $t$ is small enough.
Indeed that gap lies in $U$ and its total jump size is at most
$\sum_{d>N}(d+1)\exp(-c'd)<t/2$. The corresponding gaps
are disjoint. Their lengths $\ell$ are between $N^{-2}$ and
$N^{-1}$, so their total length is at most $|J|+o(1)$.
Each interval costs at most $(A_h+o(1))\ell/(c'')^2$.
Let the scale go to zero and then $c''\uparrow c$.
Covering $Y$ by countably many such $J$ with total length
arbitrarily close to $|Y|^*$ proves the upper bound.

For the lower bound fix $0<B<A_h$, allowing $A_h=\infty$.
Choose $t_j\downarrow0$ with $h(t_j)\log^2(1/t_j)>B$.
For $C''>C$ put $N_j=\lfloor\log(1/t_j)/C''\rfloor$,
taking a subsequence with increasing orders. For $j$ large
enough every gap at this order meeting $Y\cap J$ has both
endpoints in $U$ and their jumps exceed $t_j$. This holds
also for the finitely many small denominators by positivity.
Start arbitrarily far along the sequence. At each step keep the
gaps of Lemma~\ref{lem:dense} meeting $Y\cap J$ except those
contained in or equal to a gap kept at \emph{any} earlier step.
They are disjoint and cover $Y\cap J$ up to a null set.

In each retained gap choose one point of $Y\cap J$.
Centre an interval of diameter $t_j$ at its image. Between any
two chosen points lie the two facing endpoints of their gaps,
possibly the same rational. The distance between their images
exceeds both diameters. Thus the intervals form a packing.
The cost of each is at least
$(1-o(1))B(1-\eta)^2\ell/(C'')^2$ by the two denominator bounds.
Let the starting index tend to infinity, exhaust $U$ by intervals
$J$, and send $\eta\downarrow0$, $C''\downarrow C$, $B\uparrow A_h$.
This proves the lower bound for $P^h_0$. For any countable cover
of $F(Y)$ apply that bound to the preimages in $Y$ and sum.
This proves \eqref{eq:pack-two} and non-$\sigma$-finiteness in the
infinite case. In \eqref{eq:weights}, $c=C=\log\beta$.
A fixed nonzero affine rescaling preserves these rates.
\end{proof}

\subhead{Variable exponential rates}
Suppose $-\log w(p/d)=d\alpha(p/d)+o(d)$ uniformly, where
$\alpha$ is Riemann integrable on the closure of $U$ and bounded
above and away from zero. For $A_h<\infty$ the same argument gives
\[
               \mathcal P^h(F(Y))=A_h\int_Y^*\alpha(x)^{-2}\,\rd x .
\]
The upper integral is the infimum of the integrals over measurable
supersets in $U$. Use finite partitions at rational points and
apply \eqref{eq:pack-two} inside each piece with the infimum
and supremum of $\alpha$. The images of different pieces are
separated by positive jumps, so the lower bounds add, also
directly for $P^h_0$. Lebesgue outer measure adds across this
measurable partition. The difference of the two bounds tends
to zero by the upper and lower Riemann sums.

\section{Further consequences and scope}\label{sec:scope}

\subhead{An integral form}
The test has the equivalent form
\[
           \int_1^\infty \frac{\rd x}{x^3h(\exp(-x))}
           =\int_0^{1/\ee}\frac{\rd t}
                       {t(\log(1/t))^3h(t)} .
\]
On $[2^k,2^{k+1}]$ the integral in $x$ is between
$3/(8\cdot4^kh(\exp(-2^k)))$ and
$3/(8\cdot4^kh(\exp(-2^{k+1})))$. The shifted sum differs by
a factor of four and the removal of one term. Thus divergence
gives zero measure, and convergence gives infinite measure.
Changing the exponent argument of $h$ from $-x$ to $-cx+C$
for fixed $c>0$ and $C$ does not change the test, by the same
comparison with shifts.

\subhead{Costs that need not be monotone}
Even if the covering cost on the line is allowed to be a
nonnegative function $v$ with $v(0)=v(0+)=0$, no positive
finite limit is possible in Theorem~\ref{thm:kwon}. Indeed, if
there are intervals $[a_i,b_i]$ with $0<a_i\le b_i\to0$ and
infimum of $v$ zero on each, any bounded set can be covered
at scale $b_i$ with arbitrarily small total cost. Use equal
intervals of length in $[a_i,b_i]$ and at most
$1+\D(E)/a_i$ of them. Otherwise take $r_0>0$ small enough that
\[
                   h(r)=\inf_{r\le t\le r_0}v(t)>0
                       \quad(0<r\le r_0).
\]
Set $h(0)=0$ and extend it constantly for $r>r_0$.
Then $\hh^h=\hh^v$ on the line. The inequality $\le$ follows
from $h\le v$ at small scales. For the reverse, fix
$0<\delta<r_0$ and take $\epsilon<\delta$ with
$v(\epsilon)<h(\delta)$. For $0<r\le\epsilon$ the infimum
defining $h(r)$ can be approached with $t<\delta$. Enlarge the
$i$th covering set of diameter $r$ to an interval of such length
at cost at most $h(r)+\eta2^{-i}$, leaving singletons unchanged.
Let $\eta\downarrow0$ and then $\delta\downarrow0$. The test
for a nonmonotone cost uses this envelope.

\subhead{Formal verification}
The companion Lean 4 project proves the reciprocal bound for
arbitrary flows and the dichotomy for the literal series
\eqref{eq:kwon} in Mathlib's metric measure construction. Its
terminal results are \texttt{kwon\_series\_test},
\texttt{no\_exact\_gauge} and
\texttt{kwon\_not\_sigma\_finite} in namespace \texttt{Farey}.
The formal proof compares the ceiling series directly at a first
disagreement. It does not require the weight formula
\eqref{eq:weights}. The scale-by-scale estimates, general weights,
nonmonotone costs, packing measure and rotation correspondence are given here
as mathematical proofs outside that formalization.

\subhead{Other rational jump functions}
Theorem~\ref{thm:general} requires no explicit coding. For example,
suppose a nondecreasing pure jump function of $r>1$ has,
on a tail $r>R>1$, jumps precisely at the reduced rationals
$a/b$, satisfying
\[
       \exp(-C(a-b))\le w(a/b)\le C\exp(-c(a-b)).
\]
After reversing the value axis and setting
$x=1/(r-1)=b/(a-b)$, the new reduced denominator is $a-b$.
The theorem applies to the full tail image, including its
closure. This implication explains the connection with growth
rates of power-free languages. No assertion about those growth
rates is used in the proof for contracted rotations.

\par\medskip\noindent{\sffamily\bfseries\color{ink}Research materials and disclosure.}
The proof files \href{https://github.com/DamienHarry/farey-gauges/blob/v1.0.0/KwonAll.lean}{\texttt{KwonAll.lean}}
and \href{https://github.com/DamienHarry/farey-gauges/blob/v1.0.0/Original.lean}{\texttt{Original.lean}} include the formal series test and a corollary spelling out the countable-cover definition in the original question.
GPT-6.3 Astra was used during the research. OpenAI Codex assisted with checking references,
rerunning verification code and preparing this release. This manuscript has
not been peer reviewed.

\end{document}